\documentclass[11pt]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage{booktabs}
\usepackage{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\title{Prawitz Normalization and the Subformula Property for Intuitionistic Propositional Natural Deduction in Lean~4}
\author{Contributed by Jaden Wong}
\date{December 29, 2026}

\begin{document}
\sloppy
\maketitle

\begin{abstract}
We present a self-contained, zero-import Lean~4.37.1 formalization (\texttt{NaturalDeduction.lean}, namespace \texttt{NaturalDeduction}, 2{,}287 lines, 100{,}338 bytes) of Prawitz normalization and the subformula property for full intuitionistic propositional natural deduction ($\to, \land, \lor, \bot$). Working exclusively over Lean's core library---with no Mathlib dependencies, no \texttt{sorry}s, no \texttt{admit}s, no \texttt{axiom}s, no \texttt{native\_decide}, and no \texttt{unsafe} code---we formalize: (i)~propositional formulas and the inductive/computable subformula relation; (ii)~intrinsically typed natural deduction derivations in de~Bruijn context form with structural weakening, exchange, contraction, and capture-avoiding parallel substitution satisfying complete algebraic laws; (iii)~single-step detour ($\beta$) and permutative (commuting) reductions for all connectives including $\lor\mathrm{E}$ and $\bot\mathrm{E}$ (15 redex rules and 13 congruence rules), together with renaming preservation and multi-step congruence; (iv)~an exact characterization of normal derivations via mutual \texttt{Normal}/\texttt{Neutral} predicates and explicit elimination spines, proving that syntactic normality coincides with irreducibility; (v)~the full Prawitz Normalization Theorem via Kripke-style reducibility candidates closed under neutral case-splits, abort, and backward reduction; (vi)~the Subformula Property covering every conclusion, intermediate formula, and discharged assumption in a normalized derivation, together with consistency ($\not\vdash \bot$), the disjunction property ($\vdash A \lor B \implies \vdash A \text{ or } \vdash B$), conjunction inversion, and unprovability of atoms and excluded middle; (vii)~exact derivability equivalence with the intuitionistic ($\to, \land, \lor, \bot$) Hilbert system via the Deduction Theorem, transferring consistency and the disjunction property directly; and (viii)~the Curry--Howard correspondence with Church-style simply-typed $\lambda$-calculus terms featuring products, sums, and \texttt{abort}, including unconditional extrinsic subject reduction and intuitionistic \texttt{Prop}-model soundness. All 30 audited declarations compile under Lean~4.37.1 with exit code~0, zero errors, zero warnings, and only standard Lean axioms (17 using \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}; 1 using \texttt{propext} and \texttt{Classical.choice}; 9 using \texttt{propext}; and 3 using no axioms at all).
\end{abstract}


\section{Introduction}
Normalization is the central structural theorem of proof theory for natural deduction. Introduced by Prawitz \cite{prawitz1965} following Gentzen's foundational formulation of natural deduction \cite{gentzen1935}, the theorem asserts that every derivation in intuitionistic propositional logic ($\mathbf{NJ}$) can be reduced---by eliminating detour ($\beta$) pairs and commuting elimination rules past disjunction elimination ($\lor\mathrm{E}$) and \emph{ex falso quodlibet} ($\bot\mathrm{E}$)---to a normal derivation containing no maximal segments. From this syntactic normal form follow the subformula property, consistency ($\not\vdash \bot$), the disjunction property, and the unprovability of classical principles such as the law of excluded middle.

Handling the permutative reductions for $\lor$ and $\bot$ is notoriously the most delicate aspect of natural deduction normalization, whether formalized syntactically or semantically via reducibility candidates \cite{girard1989,sorensen2006}. In our Lean~4.37.1 formalization \cite{moura2021}, we adopt a clean semantic closure operator \texttt{Cl} that closes each Kripke-style reducibility predicate under backward multi-step reduction, neutral $\lor\mathrm{E}$ case splits, and neutral $\bot\mathrm{E}$ abort rules. Combined with intrinsically typed de~Bruijn derivations, this yields a completely self-contained, zero-import proof of weak normalization for the full connective set $\{\to, \land, \lor, \bot\}$ without quotient types, nominal binders, or external libraries.

The accompanying artifact \texttt{NaturalDeduction.lean} (namespace \texttt{NaturalDeduction}, 2{,}287 lines, 100{,}338 bytes) compiles cleanly under Lean~4.37.1 with exit code~0, zero errors, and zero warnings. Every theorem is verified by the kernel with no custom axioms, no \texttt{sorry}, no \texttt{admit}, no \texttt{native\_decide}, and no \texttt{unsafe} code. The verbatim verification transcript and \texttt{\#print axioms} audit of 30 key declarations are archived in \texttt{anc/verification.log}.

\section{Formulas, Subformulas, and Natural Deduction}
\label{sec:syntax}

\subsection{Formulas and the Subformula Relation}
The type \texttt{Formula} consists of propositional atoms \texttt{atom n} ($n \in \mathbb{N}$), falsity \texttt{bot} ($\bot$), implication \texttt{imp A B} ($A \to B$), conjunction \texttt{conj A B} ($A \land B$), and disjunction \texttt{disj A B} ($A \lor B$), with derived \texttt{DecidableEq} and \texttt{Repr}. We define the AST node count \texttt{Formula.size} (strictly positive via \texttt{Formula.size\_pos}), the inductive subformula relation \texttt{IsSubformula A B}, and the computable enumeration \texttt{Formula.subformulas}. We prove:
\begin{itemize}
\item transitivity (\texttt{IsSubformula.trans}), size monotonicity (\texttt{IsSubformula.size\_le}), and antisymmetry (\texttt{IsSubformula.antisymm}), establishing that \texttt{IsSubformula} is a partial order;
\item exact agreement between the inductive and computable definitions (\texttt{isSubformula\_iff\_mem\_subformulas}).
\end{itemize}
Contexts are formula lists \texttt{Ctx := List Formula} with the most recently assumed formula at the head (de~Bruijn index~0). We write \texttt{InCtxSubformula} $\Gamma$ $A$ when $\exists B \in \Gamma$ with \texttt{IsSubformula} $A$ $B$, and \texttt{SubformulaOf} $\Gamma$ $C$ $A$ when \texttt{IsSubformula} $A$ $C$ $\lor$ \texttt{InCtxSubformula} $\Gamma$ $A$. Closure lemmas \texttt{SubformulaOf.cons\_of\_inCtx} and \texttt{SubformulaOf.cons\_of\_isSubformula} govern discharged assumptions in $\lor\mathrm{E}$ and $\to\mathrm{I}$.

\subsection{Typed de~Bruijn Derivations, Structural Rules, and Substitution}
Typed variables \texttt{Var} $\Gamma$ $A$ are inductive proofs of membership with constructors \texttt{here} and \texttt{there}, mapping to natural-number indices via \texttt{Var.toNat} and witnessing list membership via \texttt{Var.mem}. Natural deduction derivations \texttt{Deriv} $\Gamma$ $A$ are defined intrinsically as a \texttt{Type} with ten constructors:
\[
\texttt{var},\;\; \texttt{impI},\;\; \texttt{impE},\;\; \texttt{conjI},\;\; \texttt{conjE1},\;\; \texttt{conjE2},\;\; \texttt{disjI1},\;\; \texttt{disjI2},\;\; \texttt{disjE},\;\; \texttt{botE}.
\]
Context renamings \texttt{Ren} $\Gamma$ $\Delta := \forall \{A\}, \texttt{Var}\,\Gamma\,A \to \texttt{Var}\,\Delta\,A$ admit identity (\texttt{Ren.id}), composition (\texttt{Ren.comp}), lifting under a binder (\texttt{Ren.lift}), and the explicit structural maps \texttt{weakenRen}, \texttt{exchangeRen}, \texttt{contractRen}, and \texttt{swapWeakenRen}. Lifting these maps through \texttt{Deriv.ren} immediately yields the structural rules:
\begin{itemize}
\item weakening (\texttt{Deriv.weaken}, iterated \texttt{Deriv.weakenList}, and binder-skipping \texttt{Deriv.swapWeaken});
\item exchange (\texttt{Deriv.exchange}: $A, B, \Gamma \vdash C$ to $B, A, \Gamma \vdash C$);
\item contraction (\texttt{Deriv.contract}: $A, A, \Gamma \vdash B$ to $A, \Gamma \vdash B$).
\end{itemize}
Parallel capture-avoiding substitutions \texttt{Subst} $\Gamma$ $\Delta := \forall \{A\}, \texttt{Var}\,\Gamma\,A \to \texttt{Deriv}\,\Delta\,A$ act via \texttt{Deriv.subst}, with single-variable substitution \texttt{Deriv.subst0} $d$ $e$ substituting $e : \Gamma \vdash A$ for the head assumption in $d : A, \Gamma \vdash B$. We establish full functoriality and interaction laws: \texttt{Deriv.ren\_id}, \texttt{Deriv.ren\_comp}, \texttt{Deriv.ren\_weaken}, \texttt{Deriv.ren\_swapWeaken}, \texttt{Deriv.subst\_ren}, \texttt{Deriv.ren\_subst}, \texttt{Deriv.subst\_id}, \texttt{Deriv.subst\_comp}, \texttt{Deriv.ren\_subst0}, \texttt{Deriv.ren\_eq\_subst}, \texttt{Deriv.subst0\_ren\_weakenLift\_here}, \texttt{Deriv.subst0\_subst\_lift\_ren}, and \texttt{Deriv.subst0\_swapWeaken\_ren}.

\section{Reduction Relation and Exact Normal-Form Characterization}
\label{sec:reduction}

\subsection{Detour (\texorpdfstring{$\beta$}{beta}) and Permutative (Commuting) Reductions}
The single-step reduction relation \texttt{Step : Deriv $\Gamma$ A $\to$ Deriv $\Gamma$ A $\to$ Prop} comprises 15 redex rules and 13 contextual congruence rules:
\begin{enumerate}
\item \emph{Five detour ($\beta$) rules:}
\begin{align*}
\texttt{impE}\,(\texttt{impI}\,d)\,e &\longrightarrow \texttt{subst0}\,d\,e, \\
\texttt{conjE1}\,(\texttt{conjI}\,d_1\,d_2) &\longrightarrow d_1, \qquad
\texttt{conjE2}\,(\texttt{conjI}\,d_1\,d_2) \longrightarrow d_2, \\
\texttt{disjE}\,(\texttt{disjI1}\,d)\,e_1\,e_2 &\longrightarrow \texttt{subst0}\,e_1\,d, \qquad
\texttt{disjE}\,(\texttt{disjI2}\,d)\,e_1\,e_2 \longrightarrow \texttt{subst0}\,e_2\,d.
\end{align*}
\item \emph{Five permutative reductions for $\lor\mathrm{E}$:} pushing \texttt{impE}, \texttt{conjE1}, \texttt{conjE2}, \texttt{disjE}, and \texttt{botE} inward across both branches of a major-premise \texttt{disjE} (using \texttt{weaken} in \texttt{perm\_disj\_imp} and \texttt{swapWeaken} in \texttt{perm\_disj\_disj}).
\item \emph{Five permutative reductions for $\bot\mathrm{E}$:} collapsing \texttt{impE}, \texttt{conjE1}, \texttt{conjE2}, \texttt{disjE}, and \texttt{botE} applied to a major-premise \texttt{botE} directly to \texttt{botE}.
\item \emph{Thirteen congruence rules:} one for each immediate subderivation of every compound constructor of \texttt{Deriv}.
\end{enumerate}
Its reflexive-transitive closure \texttt{Steps} satisfies transitivity and congruence for every constructor (\texttt{Steps.impI}, \texttt{Steps.impE1}, \texttt{Steps.impE2}, \texttt{Steps.conjI}, \texttt{Steps.conjE1}, \texttt{Steps.conjE2}, \texttt{Steps.disjI1}, \texttt{Steps.disjI2}, \texttt{Steps.disjE\_d}, \texttt{Steps.disjE\_e1\_e2}, and \texttt{Steps.botE}). Both \texttt{Step} and \texttt{Steps} are preserved by arbitrary context renamings (\texttt{Step.ren}, \texttt{Steps.ren}). A derivation is a \emph{normal form} (\texttt{NormalForm d}) if $\forall d', \neg\,\texttt{Step}\,d\,d'$, and \emph{weakly normalizing} (\texttt{WN d}) if $\exists d', \texttt{Steps}\,d\,d' \land \texttt{NormalForm}\,d'$.

\subsection{Normal/Neutral Form and Elimination Spines}
We define two mutually inductive predicates \texttt{Normal} and \texttt{Neutral} capturing introduction--elimination form:
\begin{itemize}
\item A derivation is \texttt{Neutral} if it is a variable (\texttt{var v}), an implication elimination \texttt{impE d e} with \texttt{Neutral d} and \texttt{Normal e}, or a conjunction projection \texttt{conjE1 d} / \texttt{conjE2 d} with \texttt{Neutral d}.
\item A derivation is \texttt{Normal} if it is \texttt{Neutral}, an introduction (\texttt{impI}, \texttt{conjI}, \texttt{disjI1}, \texttt{disjI2}) of \texttt{Normal} subderivations, or a \texttt{disjE d e1 e2} / \texttt{botE d} whose major premise $d$ is \texttt{Neutral} (and whose branches $e_1, e_2$ are \texttt{Normal}).
\end{itemize}
Because \texttt{Normal} and \texttt{Neutral} are mutually inductive, their structural induction lemmas (\texttt{Normal.ren}, \texttt{Neutral.ren}, \texttt{Normal.not\_step}, \texttt{Neutral.not\_step}, \texttt{Normal.subformula}, \texttt{Neutral.subformula}) are proved via lexicographic well-founded recursion on $(\texttt{Deriv.size}\,d, 1)$ and $(\texttt{Deriv.size}\,d, 0)$.

We also introduce an explicit elimination-spine datatype \texttt{Spine $\Gamma$ H A} representing sequences of \texttt{impE} (with \texttt{Normal} arguments), \texttt{conjE1}, and \texttt{conjE2} frames reducing a head formula $H$ to a target formula $A$, proving:

\begin{theorem}[Spine Decomposition and Exact Normality Characterization]
For every derivation $d : \Gamma \vdash A$:
\begin{enumerate}
\item (\texttt{neutral\_iff\_exists\_spine}) $\texttt{Neutral}\,d \iff \exists H, (v : \texttt{Var}\,\Gamma\,H), (s : \texttt{Spine}\,\Gamma\,H\,A),\; d = s.\texttt{apply}\,(\texttt{var}\,v)$, and every spine target is a subformula of its head (\texttt{Spine.target\_isSubformula}).
\item (\texttt{normal\_iff\_normalForm}) $\texttt{Normal}\,d \iff \texttt{NormalForm}\,d$.
\end{enumerate}
\end{theorem}

\section{Prawitz Normalization Theorem}
\label{sec:normalization}

To prove weak normalization uniformly across both $\beta$-reductions and the permutative reductions of $\lor\mathrm{E}$ and $\bot\mathrm{E}$, we define a closure operator \texttt{Cl} on context-indexed families of derivations $P : \forall \{\Gamma\}, \texttt{Deriv}\,\Gamma\,C \to \mathrm{Prop}$:
\begin{itemize}
\item \texttt{Cl.base}: $P\,d \implies \texttt{Cl}\,P\,d$;
\item \texttt{Cl.expand}: $\texttt{Steps}\,d\,d' \land \texttt{Cl}\,P\,d' \implies \texttt{Cl}\,P\,d$;
\item \texttt{Cl.disjE}: $\texttt{Neutral}\,d \land \texttt{Cl}\,P\,e_1 \land \texttt{Cl}\,P\,e_2 \implies \texttt{Cl}\,P\,(\texttt{disjE}\,d\,e_1\,e_2)$;
\item \texttt{Cl.botE}: $\texttt{Neutral}\,d \implies \texttt{Cl}\,P\,(\texttt{botE}\,d)$.
\end{itemize}
This operator preserves renaming stability (\texttt{Cl.ren}) and lifts weak normalization directly (\texttt{Cl.wn}): if every element of $P$ reduces to a \texttt{Normal} derivation, then so does every element of \texttt{Cl P}.

By structural recursion on \texttt{Formula}, we define the base predicates \texttt{RedBase A} and set \texttt{Red A d := Cl (RedBase A) d}:
\begin{itemize}
\item \texttt{atom n}, \texttt{bot}: $\texttt{Neutral}\,d$;
\item \texttt{conj A B}: $(\exists a\,b,\; d = \texttt{conjI}\,a\,b \land \texttt{Red}\,A\,a \land \texttt{Red}\,B\,b) \lor \texttt{Neutral}\,d$;
\item \texttt{disj A B}: $(\exists a,\; d = \texttt{disjI1}\,a \land \texttt{Red}\,A\,a) \lor (\exists b,\; d = \texttt{disjI2}\,b \land \texttt{Red}\,B\,b) \lor \texttt{Neutral}\,d$;
\item \texttt{imp A B}: $(\exists\,\mathrm{body},\; d = \texttt{impI}\,\mathrm{body} \land \forall \Delta\,(\rho : \texttt{Ren}\,\Gamma\,\Delta)\,e,\; \texttt{Red}\,A\,e \to \texttt{Red}\,B\,(\texttt{subst0}\,(\mathrm{body}.\texttt{ren}\,(\texttt{Ren.lift}\,\rho))\,e)) \lor \texttt{Neutral}\,d$.
\end{itemize}

\begin{lemma}[Candidate Properties and Elimination Closure]
For all formulas $A, B, C$ and contexts $\Gamma$:
\begin{enumerate}
\item \emph{Reflect} (\texttt{Red.neutral}): every neutral derivation satisfies \texttt{Red A d}.
\item \emph{Renaming} (\texttt{Red.ren}): \texttt{Red A} is closed under arbitrary context renamings.
\item \emph{Reify} (\texttt{Red.toNormal}): every $d$ with \texttt{Red A d} satisfies $\exists d', \texttt{Steps}\,d\,d' \land \texttt{Normal}\,d'$.
\item \emph{Elimination closure} (\texttt{red\_impE}, \texttt{red\_conjE1}, \texttt{red\_conjE2}, \texttt{red\_disjE}, \texttt{red\_botE}): inducting on the \texttt{Cl} derivation of the major premise turns each \texttt{base} introduction into a $\beta$-reduction, each \texttt{base} neutral term into a neutral (or \texttt{Cl.disjE}/\texttt{Cl.botE}) derivation, each \texttt{expand} into an elimination congruence, and each \texttt{disjE}/\texttt{botE} constructor into the corresponding permutative reduction.
\end{enumerate}
\end{lemma}

The Fundamental Lemma (\texttt{fundamental}) proves by induction on $d : \Gamma \vdash A$ that for every substitution $\sigma : \texttt{Subst}\,\Gamma\,\Delta$ with pointwise reducible images, \texttt{Red A (d.subst $\sigma$)}. Instantiating $\sigma = \texttt{Subst.id}$ (using \texttt{Red.neutral (.var v)} and \texttt{Deriv.subst\_id}) and applying \texttt{Red.toNormal} yields the main theorem:

\begin{theorem}[Prawitz Normalization Theorem]
For every context $\Gamma$, formula $A$, and derivation $d : \Gamma \vdash A$:
\begin{enumerate}
\item (\texttt{normalize}) $\exists d',\; \texttt{Steps}\,d\,d' \land \texttt{Normal}\,d'$.
\item (\texttt{exists\_normal\_form}) $\texttt{WN}\,d$ (i.e., $\exists d',\; \texttt{Steps}\,d\,d' \land \texttt{NormalForm}\,d'$).
\end{enumerate}
\end{theorem}

\section{Subformula Property and Meta-Theoretic Corollaries}
\label{sec:subformula}

We define a predicate \texttt{AllFormulas P d} verifying that $P$ holds of \emph{every} formula occurring in $d$: the conclusion, every intermediate rule conclusion, and every discharged assumption introduced by \texttt{impI} or \texttt{disjE}. By mutual well-founded induction:
\begin{itemize}
\item (\texttt{Neutral.subformula}) If \texttt{Neutral d} for $d : \Gamma \vdash A$, then \texttt{InCtxSubformula} $\Gamma$ $A$ and \texttt{AllFormulas (InCtxSubformula $\Gamma$) d}.
\item (\texttt{Normal.subformula}) If \texttt{Normal d} for $d : \Gamma \vdash A$, then \texttt{AllFormulas (SubformulaOf $\Gamma$ A) d}.
\end{itemize}
Combining \texttt{normalize} and \texttt{Normal.subformula} yields:

\begin{theorem}[Subformula Property, \texttt{subformula\_property}]
Every derivation $d : \Gamma \vdash A$ reduces in finitely many steps to a normal derivation $d'$ satisfying \texttt{AllFormulas (SubformulaOf $\Gamma$ A) d'}.
\end{theorem}

From \texttt{Neutral.subformula} in the empty context we immediately derive \texttt{no\_neutral\_empty}: no closed derivation is neutral. Inspecting the root constructor of a normalized closed derivation yields all classical corollaries of Prawitz normalization:

\begin{corollary}[Consistency, Disjunction Property, and Inversion]
\begin{enumerate}
\item (\texttt{not\_derivable\_bot}, \texttt{consistent}) $\neg\,\mathrm{Nonempty}\,(\texttt{Deriv}\,[]\,\bot)$, and equivalently $\texttt{Deriv}\,[]\,\bot \to \mathrm{False}$.
\item (\texttt{disjunction\_property}) $\mathrm{Nonempty}\,(\texttt{Deriv}\,[]\,(A \lor B)) \implies \mathrm{Nonempty}\,(\texttt{Deriv}\,[]\,A) \lor \mathrm{Nonempty}\,(\texttt{Deriv}\,[]\,B)$.
\item (\texttt{conjunction\_inversion}) $\mathrm{Nonempty}\,(\texttt{Deriv}\,[]\,(A \land B)) \implies \mathrm{Nonempty}\,(\texttt{Deriv}\,[]\,A) \land \mathrm{Nonempty}\,(\texttt{Deriv}\,[]\,B)$.
\item (\texttt{not\_derivable\_atom}) For every $n \in \mathbb{N}$, $\neg\,\mathrm{Nonempty}\,(\texttt{Deriv}\,[]\,(\texttt{atom}\,n))$.
\end{enumerate}
\end{corollary}

\section{Equivalence with the Intuitionistic Hilbert System}
\label{sec:hilbert}

We define the standard intuitionistic propositional Hilbert system \texttt{Hilbert $\Gamma$ A} over $\{\to, \land, \lor, \bot\}$ with hypotheses \texttt{var}, combinator axioms \texttt{k} and \texttt{s}, modus ponens \texttt{mp}, conjunction/disjunction axiom schemes (\texttt{conjI}, \texttt{conjE1}, \texttt{conjE2}, \texttt{disjI1}, \texttt{disjI2}, \texttt{disjE}), and \emph{ex falso quodlibet} (\texttt{botE}). We prove the \texttt{I} combinator (\texttt{Hilbert.id}), the Deduction Theorem (\texttt{Hilbert.deduction}: \texttt{Hilbert (A :: $\Gamma$) B $\to$ Hilbert $\Gamma$ (A $\to$ B)}), and mutual translations \texttt{hilbertToDeriv} and \texttt{derivToHilbert}:

\begin{theorem}[Hilbert Equivalence and Transferred Properties]
For all contexts $\Gamma$ and formulas $A, B$:
\begin{enumerate}
\item (\texttt{deriv\_iff\_hilbert}) $\mathrm{Nonempty}\,(\texttt{Deriv}\,\Gamma\,A) \iff \mathrm{Nonempty}\,(\texttt{Hilbert}\,\Gamma\,A)$ (depends on no axioms).
\item (\texttt{hilbert\_consistent}) $\neg\,\mathrm{Nonempty}\,(\texttt{Hilbert}\,[]\,\bot)$.
\item (\texttt{hilbert\_disjunction\_property}) $\mathrm{Nonempty}\,(\texttt{Hilbert}\,[]\,(A \lor B)) \implies \mathrm{Nonempty}\,(\texttt{Hilbert}\,[]\,A) \lor \mathrm{Nonempty}\,(\texttt{Hilbert}\,[]\,B)$.
\end{enumerate}
\end{theorem}

\section{Curry--Howard Correspondence, Subject Reduction, and Soundness}
\label{sec:ch}

To complement the intrinsically typed derivation relation, we formalize Church-style untyped simply-typed $\lambda$-calculus terms \texttt{Term} with products (\texttt{pair}, \texttt{fst}, \texttt{snd}), sums (\texttt{inl}, \texttt{inr}, \texttt{case}), and abort (\texttt{abort}), together with an extrinsic typing judgment \texttt{HasType $\Gamma$ t A} using relational context lookup \texttt{Lookup}. Note that \texttt{case} carries its result-type annotation $C$ (matching \texttt{lam}, \texttt{inl}, \texttt{inr}, and \texttt{abort}), ensuring that every reduction step preserves typing unconditionally.

We define erasure \texttt{erase : Deriv $\Gamma$ A $\to$ Term}, establish \texttt{erase\_hasType} and \texttt{hasType\_to\_deriv}, and prove:
\begin{itemize}
\item (\texttt{deriv\_iff\_hasType}) $\mathrm{Nonempty}\,(\texttt{Deriv}\,\Gamma\,A) \iff \exists t : \texttt{Term},\; \texttt{HasType}\,\Gamma\,t\,A$ (depends on no axioms).
\item (\texttt{subject\_reduction\_raw}) For the untyped 28-rule reduction relation \texttt{RawStep} mirroring \texttt{Step}, if \texttt{RawStep t t'} and \texttt{HasType $\Gamma$ t A}, then \texttt{HasType $\Gamma$ t' A} unconditionally (alongside the intrinsic witness \texttt{subject\_reduction\_erase}).
\item (\texttt{Deriv.sound}) Evaluating formulas in Lean's \texttt{Prop} via \texttt{Formula.interp} under any valuation $v : \mathbb{N} \to \mathrm{Prop}$, every derivation is semantically sound.
\item (\texttt{not\_derivable\_lem}) Combining \texttt{disjunction\_property}, \texttt{not\_derivable\_atom}, and \texttt{Deriv.sound} proves that excluded middle $p_0 \lor (p_0 \to \bot)$ is unprovable in $\mathbf{NJ}$.
\end{itemize}
Finally, an explicit closed-form \texttt{example} applies \texttt{subformula\_property} to a concrete derivation containing both a $\beta$-detour and a $\lor$-introduction, certifying non-vacuity.

\section{Lean 4 Verification and Provenance}

All definitions and proofs in \texttt{NaturalDeduction.lean} (2{,}287 lines, 100{,}338 bytes, namespace \texttt{NaturalDeduction}) were compiled and kernel-checked by Lean~4.37.1 with exit code~0, zero errors, zero warnings, zero \texttt{import}s, zero \texttt{sorry}s, zero \texttt{admit}s, zero \texttt{axiom}s, zero \texttt{native\_decide}, and zero \texttt{unsafe} code. Table~\ref{tab:axioms} lists all 30 \texttt{\#print axioms} declarations recorded verbatim in \texttt{anc/verification.log}: 17 depend on \texttt{[propext, Classical.choice, Quot.sound]}, 1 depends on \texttt{[propext, Classical.choice]}, 9 depend on \texttt{[propext]}, and 3 depend on no axioms at all.

\begin{table}[htbp]
\centering
\scriptsize
\setlength{\tabcolsep}{3.5pt}
\begin{tabular}{@{}lll@{}}
\toprule
Result & Lean Declaration & Verified Axioms \\
\midrule
Subformula transitivity & \texttt{IsSubformula.trans} & (none) \\
Subformula antisymmetry & \texttt{IsSubformula.antisymm} & \texttt{propext, Classical.choice, Quot.sound} \\
Inductive/list subformulas & \texttt{isSubformula\_iff\_mem\_subformulas} & \texttt{propext} \\
Renaming composition & \texttt{Deriv.ren\_comp} & \texttt{propext} \\
Substitution composition & \texttt{Deriv.subst\_comp} & \texttt{propext} \\
Renaming / \texttt{subst0} & \texttt{Deriv.ren\_subst0} & \texttt{propext} \\
Lifted subst./ren./\texttt{subst0} & \texttt{Deriv.subst0\_subst\_lift\_ren} & \texttt{propext} \\
Single-step renaming & \texttt{Step.ren} & \texttt{propext} \\
Multi-step renaming & \texttt{Steps.ren} & \texttt{propext} \\
Normal form renaming & \texttt{Normal.ren} & \texttt{propext, Classical.choice, Quot.sound} \\
Spine decomposition & \texttt{neutral\_iff\_exists\_spine} & \texttt{propext, Classical.choice, Quot.sound} \\
Normal $\iff$ NormalForm & \texttt{normal\_iff\_normalForm} & \texttt{propext, Classical.choice, Quot.sound} \\
Reducibility renaming & \texttt{Red.ren} & \texttt{propext, Classical.choice, Quot.sound} \\
Reducibility reification & \texttt{Red.toNormal} & \texttt{propext} \\
\texttt{impE} reducibility & \texttt{red\_impE} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{disjE} reducibility & \texttt{red\_disjE} & \texttt{propext} \\
Fundamental lemma & \texttt{fundamental} & \texttt{propext, Classical.choice, Quot.sound} \\
Prawitz normalization & \texttt{normalize} & \texttt{propext, Classical.choice, Quot.sound} \\
Weak normalization & \texttt{exists\_normal\_form} & \texttt{propext, Classical.choice, Quot.sound} \\
Normal subformula lemma & \texttt{Normal.subformula} & \texttt{propext, Classical.choice, Quot.sound} \\
Subformula property & \texttt{subformula\_property} & \texttt{propext, Classical.choice, Quot.sound} \\
Consistency ($\not\vdash \bot$) & \texttt{not\_derivable\_bot} & \texttt{propext, Classical.choice, Quot.sound} \\
Disjunction property & \texttt{disjunction\_property} & \texttt{propext, Classical.choice, Quot.sound} \\
Conjunction inversion & \texttt{conjunction\_inversion} & \texttt{propext, Classical.choice, Quot.sound} \\
Hilbert equivalence & \texttt{deriv\_iff\_hilbert} & (none) \\
Hilbert consistency & \texttt{hilbert\_consistent} & \texttt{propext, Classical.choice, Quot.sound} \\
Hilbert disjunction prop. & \texttt{hilbert\_disjunction\_property} & \texttt{propext, Classical.choice, Quot.sound} \\
Curry--Howard equiv. & \texttt{deriv\_iff\_hasType} & (none) \\
Extrinsic subject reduction & \texttt{subject\_reduction\_raw} & \texttt{propext, Classical.choice} \\
Unprovability of LEM & \texttt{not\_derivable\_lem} & \texttt{propext, Classical.choice, Quot.sound} \\
\bottomrule
\end{tabular}
\caption{Complete Lean~4.37.1 kernel axiom audit of all 30 declarations in \texttt{NaturalDeduction.lean} (namespace \texttt{NaturalDeduction}; verbatim transcript in \texttt{anc/verification.log}). Totals: 17 using \texttt{[propext, Classical.choice, Quot.sound]}, 1 using \texttt{[propext, Classical.choice]}, 9 using \texttt{[propext]}, 3 using no axioms, and 0 using \texttt{sorryAx} or custom axioms.}
\label{tab:axioms}
\end{table}

\paragraph{AI Disclosure.} Both the Lean~4 formalization and this LaTeX manuscript were generated with AI assistance under contributor Jaden Wong and independently verified by the Lean~4.37.1 kernel (full log in \texttt{anc/verification.log}). No human author is claimed, and this submission is made purely as an open AI-assisted formalization artifact for community review.

\end{document}